\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.06in,top=.88in,bottom=.94in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{14568C}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={A signed sum of reciprocal Fibonacci squares},
  pdfauthor={twinheterodox},pdfsubject={Irrationality and algebraic bases of a conductor-three Lambert series}}
\pdftrailerid{}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\pluslog}{\log^{+}}
\title{\vspace{-2.2em}\LARGE A signed sum of reciprocal Fibonacci squares}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{\small December 6, 2026}
\begin{document}
\maketitle
\begin{abstract}
Take the even-index Fibonacci numbers in order. Add the reciprocal square of
the first, subtract that of the second, skip the third, and repeat. We prove
that the resulting sum lies outside \(\Q(\sqrt5)\), answering a question of
Krisman \cite[Remark~9.5(2)]{krisman}. The same pattern gives a sum outside
\(\Q(\sqrt{T^2-4})\) for every
integer \(T\ge3\) when the even-index Fibonacci numbers are replaced by the
sequence \(U_0=0,\ U_1=1,\ U_{n+1}=TU_n-U_{n-1}\), starting at \(U_1\).
More generally, the Lambert series \(\sum_{m\ge1}m/(b^m+1+b^{-m})\)
lies outside \(\Q(b)\) for every Pisot or Salem number \(b\).
\end{abstract}

\section{The Fibonacci question}
Write \(F_0=0,\ F_1=1,\ F_{n+2}=F_{n+1}+F_n\). The even-index Fibonacci
numbers \(F_2,F_4,F_6,\ldots\) begin \(1,3,8,21,55,144\).
Their unsigned reciprocal-square sum \(\sum_{n\ge1}1/F_{2n}^2\) is
transcendental by a theorem of Duverney, Ke.~Nishioka, Ku.~Nishioka
and Shiokawa \cite[1998 exposition, Theorem~2]{dnns}.
What happens when we add, subtract and skip these same reciprocal squares in
turn? Krisman singled out the irrationality of this sum in
\cite[Remark~9.5(2)]{krisman}.

\begin{theorem}\label{thm:fib}
The number
\[
 X=\sum_{k=0}^{\infty}
      \left(\frac{1}{F_{6k+2}^{\,2}}-\frac{1}{F_{6k+4}^{\,2}}\right)
   =1-\frac1{3^2}+\frac1{21^2}-\frac1{55^2}+\cdots
\]
lies outside \(\Q(\sqrt5)\). In particular, \(X\) is irrational.
\end{theorem}

Ei, Luca and Tachiya studied character-weighted sums with first powers
\(1/F_n\) \cite{elt}. Even knowing that the two positive subsums in
\(X\) were each irrational would leave open whether their difference is
rational. Theorem~\ref{thm:fib} rules out every value
\(u+v\sqrt5\) with \(u,v\in\Q\).

To see why this particular field occurs, put \(\phi=(1+\sqrt5)/2\).
Binet's formula writes \(F_{2n}=(\phi^{2n}-\phi^{-2n})/\sqrt5\). Thus the
reciprocal square introduces powers of \(b=\phi^4=(7+3\sqrt5)/2\).
This base and its reciprocal are the two roots of \(t^2-7t+1\).

\subsection*{A Lambert series and the proof of Theorem~\ref{thm:fib}}
Let \(\chi=\chi_{-3}\) take the values \(1,-1,0\) at \(1,2,0\bmod 3\),
respectively. For real \(b>1\) and \(g(z)=z/(1-z)^2\), put
\begin{equation}\label{eq:xi}
 \xi(b)=\sum_{n\ge1}\chi(n)g(b^{-n})
       =\sum_{m\ge1}\frac{m}{b^m+1+b^{-m}} .
\end{equation}
Indeed \(g(z)=\sum_{m\ge1}mz^m\), and
\(\sum_{n\ge1}\chi(n)z^n=(z-z^2)/(1-z^3)=z/(1+z+z^2)\).
Both expansions converge absolutely at the arguments in \eqref{eq:xi}.

\begin{theorem}\label{thm:field}
Let \(b>1\) be a real algebraic integer. If every conjugate of \(b\) other
than \(b\) has modulus at most one, then \(\xi(b)\notin\Q(b)\).
\end{theorem}

Among the bases in the theorem, those with all other conjugates strictly
inside the unit circle are the Pisot numbers, including every integer
\(b\ge2\). Those with a conjugate on the circle are the Salem numbers.
Krisman proved the integer-base
case \cite[Theorem~1.1]{krisman}. The algebraic-base assertion lets us
return to Fibonacci numbers.

\begin{proof}[Proof of Theorem~\ref{thm:fib}]
For \(b=\phi^4\), squaring Binet's formula gives
\[
 \frac1{F_{2n}^2}=\frac{5}{b^n+b^{-n}-2}
                 =5g(b^{-n}).
\]
The signs defining \(X\) give \(X=\sum_{n\ge1}\chi(n)/F_{2n}^2=5\xi(b)\).
Here \(\Q(b)=\Q(\sqrt5)\) and the conjugate \(b^{-1}\) lies in \((0,1)\).
Theorem~\ref{thm:field}, proved in Section~\ref{sec:norm}, gives
\(X\notin\Q(\sqrt5)\). Section~\ref{sec:quadratic} gives a second
proof using the reciprocal conjugate directly.
\end{proof}

There are two natural parameters in this problem. The integer base in
\eqref{eq:xi} gives Krisman's theorem. The integer in the recurrence
for \(F_{2n}\) is its trace \(T=3\), since \(F_{2n+2}=3F_{2n}-F_{2n-2}\).
As the next statement shows, an integer trace \(T\ge3\) gives a
\emph{quadratic} base in \eqref{eq:xi}.

\begin{corollary}\label{cor:trace}
For each integer \(T\ge3\), set \(U_0=0,\ U_1=1,\ U_{n+1}=TU_n-U_{n-1}\).
Then
\[
 \sum_{n\ge1}\frac{\chi(n)}{U_n^2}\ \notin\ \Q\bigl(\sqrt{T^2-4}\bigr).
\]
For every integer \(a\ge1\) one also has
\(\sum_{n\ge1}\chi(n)/F_{2an}^2\notin\Q(\sqrt5)\).
\end{corollary}

\begin{proof}
Put \(x=(T+\sqrt{T^2-4})/2\). The recurrence gives
\(U_n=(x^n-x^{-n})/(x-x^{-1})\), so the first sum equals
\((T^2-4)\xi(x^2)\). The base \(x^2=(T^2-2+T\sqrt{T^2-4})/2\)
has conjugate \(x^{-2}<1\), is an algebraic integer, and generates
\(\Q(\sqrt{T^2-4})\). Apply Theorem~\ref{thm:field}. For the second sum,
Binet's formula gives \(5\xi(\phi^{4a})\). The two conjugates of
\(\phi^{4a}\) are distinct and reciprocal, so the same theorem applies.
\end{proof}

Corollary~\ref{cor:trace} settles all integer traces \(T\ge3\) in Krisman's
Conjecture~1.3 for weight two and \(\chi_{-3}\). At \(T=2\) the recurrence
gives \(U_n=n\), and the sum becomes \(L(2,\chi_{-3})\). Calegari, Dimitrov
and Tang proved the stronger linear independence of
\(1,\zeta(2),L(2,\chi_{-3})\) \cite{cdt}. For nonintegral rational
traces \(T=B+B^{-1}\) with \(B\ge2\) an integer, the sum equals
\((B-B^{-1})^2\xi(B^2)\). For instance \(T=5/2\) gives
\((9/4)\xi(4)\), covered by Krisman's integer-base theorem
\cite[Corollary~1.2]{krisman}. Irrationality for all rational traces
\(T\ge2\) remains open.

\section{What an algebraic base requires}\label{sec:det}
At integer bases, Krisman constructs a sequence of determinants which,
under a rationality assumption, give nonzero integers tending to zero.
For the Fibonacci sum the analogous construction gives algebraic integers
in \(\Q(\sqrt5)\). For instance, the powers of \((7-3\sqrt5)/2\) tend
to zero at one embedding while their norms are all one. To rule out
this behavior we need an estimate at the other embedding as well.

We retain Krisman's determinant and its conductor-three denominator
estimate. Following the conductor-four argument in \cite[\S\S3, 5]{lucas},
we first make the normalized determinant a polynomial in the base \(t\)
and a prospective value \(Y\). An embedding then acts on this finite
polynomial term by term. We will show exponential decay of order \(K^3\)
at \(t=b,\ Y=\xi(b)\), where \(K\) is the matrix size, and bound the
growth at \emph{any} fixed \(Y\) for \(|t|\le1\) by the exponential of
\(o(K^3)\). This is enough to make the product over all embeddings small.

\subsection*{Encoding the tails}
Regard \(t\) as an indeterminate. The partial sums and moments needed for
the construction are
\[
 S_j=\sum_{n=1}^{j}\chi(n)\frac{t^n}{(t^n-1)^2},\qquad
 \nu_0=0,\qquad \nu_j=\frac{j t^j}{1+t^j+t^{2j}}\quad(j\ge1).
\]
At a real base \(b>1\) both arise from the linear functional
\[
 \mathcal L(h)=\sum_{n\ge1}\chi(n)\, b^{-n}h'(b^{-n}).
\]
Indeed \(\mathcal L(s^j)=\nu_j\) at \(t=b\). For the simple pole
\(h(s)=(1-s/b^{3a})^{-1}\) its differentiated value is
\(b^{-n}h'(b^{-n})=g(b^{-(n+3a)})\). A shift of \(3a\) preserves the
character, so \(\mathcal L(h)=\xi(b)-S_{3a}\). This explains the pole
positions and why a single variable \(Y\) can stand for the unknown
series in every tail.

Choose \(K\ge2,\ M=\lfloor7K/8\rfloor\), put \(r_a=t^{3a}\) for
\(1\le a\le M\), and write \(D(s)=\prod_{a=1}^M(1-s/r_a)\).
Use partial fractions to define \(L_Y\) on rational functions with
denominator \(D\) by
\[
 L_Y(s^j)=\nu_j,\qquad L_Y\bigl((1-s/r_a)^{-1}\bigr)=Y-S_{3a}.
\]
The determinant of Krisman \cite[\S2]{krisman}, written with base \(t\)
in place of his parameter \(1/t\), is
\begin{equation}\label{eq:delta}
 \Delta_K(t,Y)=\det\bigl[L_Y(s^{i+j}/D(s))\bigr]_{0\le i,j<K}.
\end{equation}
Its \(Y\)-degree is at most \(M\). Indeed the coefficient of the pole
\((1-s/r_a)^{-1}\) in \(s^{i+j}/D\) is a fixed scalar times
\(r_a^i r_a^j\). Thus the coefficient of \(Y\) in the matrix is a sum of
\(M\) rank-one matrices. Multilinearity in the columns gives the degree
bound.

\subsection*{Two rows}
For \(K=2\) there is a single pole \(r=t^3\). Write \(H=Y-S_3\).
The identity \(s/(1-s/r)=r((1-s/r)^{-1}-1)\), followed by one more
multiplication by \(s\), gives
\[
 \Delta_2(t,Y)=
 \det\begin{pmatrix}H&rH\\rH&r^2H-r\nu_1\end{pmatrix}
 =-t^3\nu_1 H.
\]
Here \(S_3=t/(t-1)^2-t^2/(t^2-1)^2\) and
\(\nu_1=t/(1+t+t^2)\). Clear the denominators by
\(C_2(t)=(t^2-1)^2(t^2+t+1)\), then remove the factor \(t^3\). What
remains is the integer polynomial
\begin{equation}\label{eq:two}
 t^{-3}C_2(t)\Delta_2(t,Y)
 =t^2(t^2+t+1)-t(t^2-1)^2Y .
\end{equation}
At \(t=b\) and \(t=b^{-1}\) the same formula can now be evaluated at
any \(Y\). We next do this in every size \(K\), keeping track of how much
decay survives the clearing of denominators.

\section{Decay at the real base}\label{sec:real}
Fix a real \(b>1\) and write \(q=b^{-1}\).
Krisman's real-variable argument supplies the decay and nonvanishing estimates
\begin{align}
 \log|\Delta_K(b,\xi(b))|&\le -\tfrac14 K^3\log b+O_b(K^2),\label{eq:decay}\\
 \Delta_K(b,\xi(b))&\ne0\quad\text{for infinitely many }K.\label{eq:nonzero}
\end{align}
We recall why both hold throughout \(0<q<1\), including bases \(1<b<2\).

For \eqref{eq:decay}, only the nodes \(q,q^2,q^4,q^5,\ldots\) contribute
to \(\mathcal L\). In the matrix \eqref{eq:delta} change the monomial of
degree \(j\) to the monic polynomial \(B_j\) whose \(j\) roots, in order,
are the first \(j\) terms of \(q,q,q^2,q^2,q^4,q^4,\ldots\).
The triangular change of basis preserves the determinant. Repeating each
root twice kills the derivative as well as the value at that node.
The product of the moduli of the roots of \(B_j\) is \(q^{a_j}\) with
\(a_j=3j^2/8+O(j)\). Indeed the \(m\)-th active node has exponent
\(\lceil3m/2\rceil-1\), and each exponent occurs twice in this list.
After the vanished terms have been discarded, the entry with factors
\(B_iB_j\) is \(O_b((i+j+1)q^{a_i+a_j})\)
\cite[Lemma~3.1 and Proposition~3.2]{krisman}. In that estimate the ratio
of the remaining node sum to its first node is at most \((1-q)^{-1}\).
On \(|s|\le q\), the weight \(1/D(s)\) is bounded by
\(\prod_{a\ge1}(1-q^{3a+1})^{-1}\), and its logarithmic derivative is
bounded by \(\sum_{a\ge1}q^{3a}/(1-q^{3a+1})\). These are finite for
each fixed \(q<1\). Extracting \(q^{a_i}\) from row \(i\) and \(q^{a_j}\)
from column \(j\), Hadamard's inequality gives \eqref{eq:decay} because
\(2\sum_{j<K}a_j=K^3/4+O(K^2)\). Cubic decay of a Hankel determinant
on geometric nodes occurs already in Zudilin's work on the generalized
\(q\)-logarithm \cite[\S4, (8)]{zudilin}. Here the signs remove every
third node and the derivative requires double roots.

For \eqref{eq:nonzero}, the transform of the functional is
\[
 \mathcal F(z)=\mathcal L\bigl((z-s)^{-1}\bigr)
              =\sum_{n\ge1}\frac{\chi(n)q^n}{(z-q^n)^2}.
\]
It has a genuine double pole at every active node and cannot be rational.
Krisman's interpolation argument \cite[Proposition~4.1]{krisman} shows
why this forces infinitely many nonzero determinants. Suppose
\(\Delta_K(b,\xi(b))=0\). Choose a nonzero vector \((c_0,\ldots,c_{K-1})\)
in the kernel of the matrix in \eqref{eq:delta} and set
\(Q_K(s)=\sum_{j=0}^{K-1}c_js^j\). The \(K\) row equations say that
\(\mathcal L(s^iQ_K(s)/D(s))=0\) for \(0\le i<K\).
To collect these moments, apply \(\mathcal L\) in the variable \(s\) and set
\[
 R_K(z)=\mathcal L_s\!\left(\frac{Q_K(s)}{D(s)(z-s)}\right)
       =\sum_{i\ge0}\frac{\mathcal L_s(s^i Q_K(s)/D(s))}{z^{i+1}}
 \qquad (|z|>q).
\]
The first \(K\) coefficients vanish, so \(R_K(z)=O(z^{-K-1})\) at infinity.
Now define
\[
 T_K(z)=\mathcal F(z)Q_K(z)-D(z)R_K(z)
       =\mathcal L_s\!\left(
          \frac{Q_K(z)D(s)-D(z)Q_K(s)}{(z-s)D(s)}\right).
\]
The numerator is divisible by \(z-s\), so \(T_K\) is a polynomial in
\(z\). The error \(\mathcal F Q_K-T_K=D R_K\) vanishes at the \(M\)
roots \(r_a=b^{3a}>1\) of \(D\), since \(R_K\) is analytic there.
At infinity the error is \(O(z^{M-K-1})\), since \(\deg D=M\).

If the next determinant also vanishes, \(T_K Q_{K+1}-T_{K+1}Q_K\)
vanishes at all \(M\) common points. The bounds at infinity give it degree
at most \(M-1\), since the number of interpolation points increases by at
most one. Thus \(T_K/Q_K=T_{K+1}/Q_{K+1}\). If all sufficiently
large determinants vanished, the common reduced fraction \(T/Q\) would
give a fixed nonzero Laurent series \(\mathcal FQ-T\) at infinity.
Multiplying it by \(Q_K/Q\), a nonzero polynomial, cannot send its leading
exponent to \(-\infty\), whereas \(M-K-1\to-\infty\). This proves
\eqref{eq:nonzero}.

\subsection*{How much of the decay survives}
Let \(\Phi_d\) denote the \(d\)-th cyclotomic polynomial and set
\[
 C_K(t)=\prod_{d\ge1}\Phi_d(t)^{e_d},\qquad
 E=\tfrac32M(M+1)(K-1),
\]
where \(e_d\) are the nonnegative exponents of
\cite[Definition~6.2]{krisman}. Krisman adapts the conductor-four
calculations in \cite[\S\S3--4]{uplift} to obtain the following
conductor-three estimates. First, \(C_K(t)\Delta_K(t,Y)\in\Z[t,t^{-1},Y]\) by
\cite[Corollary~6.8]{krisman}, since replacing \(1/t\) by \(t\) in the
cyclotomic product changes it by a unit of \(\Z[t,t^{-1}]\).
Second, evaluation at a rational prime \(p\) gives
\(\Delta_K(p,Y)\in p^E\Z_{(p)}[Y]\) by \cite[Proposition~5.1]{krisman}.
Third, the cost of clearing all the roots of unity satisfies
\begin{equation}\label{eq:cost}
 \deg C_K\le 1.3412884\,K^3+O(K^2\log^2(2K)),\qquad
 e_d\ll K^2/d,\qquad e_d=0\quad(d>6K).
\end{equation}
The degree bound is \cite[Lemma~7.5 and Proposition~7.6(i)]{krisman}.
For the pointwise estimate, the proof of that lemma gives
\(e_d\ll M^2/d+1\) if \(3\nmid d\) and \(e_{3j}\ll M^2/j+2K\)
on the stated support.

\begin{lemma}\label{lem:poly}
The normalization \(P_K(t,Y)=t^{-E}C_K(t)\Delta_K(t,Y)\) belongs to
\(\Z[t,Y]\) and has degree at most \(M\) in \(Y\).
\end{lemma}
\begin{proof}
All coefficients in \(Y\) are already integer Laurent polynomials in
\(t\). Suppose one has lowest term \(A t^{-h}\) with \(h>0\).
Choose a prime \(p\nmid A\). Its value at \(t=p\), multiplied by \(p^h\),
is \(A\bmod p\). But every coefficient of \(P_K(p,Y)\) is \(p\)-integral
by the second arithmetic estimate and \(C_K(p)\in\Z\). The same product
must be zero modulo \(p\), a contradiction. The construction of
\eqref{eq:delta} gives the degree bound.
\end{proof}

For fixed \(b>1\), the cyclotomic product formula gives
\(\log|\Phi_d(b)|=\varphi(d)\log b+O_b(1)\), uniformly in \(d\), since
\(\sum_{j\ge1}|\log(1-b^{-j})|<\infty\). Here \(\varphi\) is Euler's
totient. From \eqref{eq:cost}, \(\sum_de_d=O(K^2\log(2K))\).
Combine this estimate with \eqref{eq:decay} and
\(E=\tfrac32(7/8)^2K^3+O(K^2)\) to obtain
\begin{equation}\label{eq:realP}
 \log|P_K(b,\xi(b))|\le -\delta K^3\log b+O_b(K^2\log^2(2K)).
\end{equation}
Here \(\delta=\tfrac14+\tfrac32(7/8)^2-1.3412884=0.0571491\).
The choice of seven poles per eight rows on average makes the two savings,
one from the real determinant and one from \(t^{-E}\), exceed the degree
of the denominator. This positive margin is what the conjugates must
preserve.

\section{The conjugates and the norm}\label{sec:norm}
A field embedding sends a polynomial value \(P_K(b,\xi(b))\) to
\(P_K(\sigma(b),\sigma(\xi(b)))\) if \(\xi(b)\in\Q(b)\).
The second coordinate is unknown. The next estimate holds for
every fixed complex value of that coordinate, even at a base on the
unit circle. Write \(\pluslog x=\log\max(1,x)\) for \(x\ge0\).

\begin{lemma}\label{lem:disk}
For every fixed \(Y\in\C\),
\[
 \max_{|t|\le1}\pluslog|P_K(t,Y)|=O_Y(K^2\log^3(2K)).
\]
\end{lemma}
\begin{proof}
The entries of \(\Delta_K\) can have poles at roots of unity, while
Lemma~\ref{lem:poly} gives a polynomial after normalization. Estimate its
factors on \(|t|=R=1+1/K\), then apply the maximum modulus principle
to the polynomial. This choice puts the circle far enough from the poles
to bound every entry, while \(R^{\deg C_K}=\exp(O(K^2))\).

On this circle \(1<|r_a|\le e^3\), and
\(|1-r_a/r_c|\ge1/(K+1)\) for \(a\ne c\), by the difference of their
moduli. Thus each partial-fraction coefficient of \(1/D\) has modulus
at most \((K+1)^{M-1}\). Also \(|S_{3a}|=O(K^3)\) and
\(|\nu_j|=O(K^2)\) for \(1\le j\le2K\), using
\(|t^n-1|\ge1/K\) and \(\nu_j=j t^j(t^j-1)/(t^{3j}-1)\).
For a single pole, \(V_{a,j}=L_Y(s^j/(1-s/r_a))\) obeys
\[
 V_{a,0}=Y-S_{3a},\qquad V_{a,j+1}=r_a(V_{a,j}-\nu_j).
\]
Iteration to \(j\le2K\) bounds \(|V_{a,j}|\) by
\(\exp(O_Y(K+\log(2K)))\). Multiplication by the partial-fraction
coefficients of \(1/D\) and summation over \(a\) bound each entry of
\eqref{eq:delta} by \(\exp(O_Y(K\log(2K)))\). Hadamard's inequality
gives \(\pluslog|\Delta_K|=O_Y(K^2\log(2K))\).

For the remaining factor, \(1/(K+1)\le |1-t^{-h}|\le2\) for every
\(h\ge1\). The M\"obius product formula for \(\Phi_d(t)\) gives
\[
 \log|\Phi_d(t)|\le \varphi(d)\log R+\tau(d)\log(2K+2),
\]
where \(\tau(d)\) is the number of divisors of \(d\).
By \eqref{eq:cost},
\(\sum_d e_d\tau(d)\ll K^2\sum_{uv\le6K}(uv)^{-1}
 =O(K^2\log^2(2K))\).
It follows that \(\pluslog|C_K(t)|=O(K^2\log^3(2K))\).
Since \(|t^{-E}|\le1\) on the circle, this proves the required bound
there and hence throughout its interior.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
Suppose \(\xi(b)\in F=\Q(b)\), and choose an integer \(h\ge1\) such that
\(h\xi(b)\) is an algebraic integer. By Lemma~\ref{lem:poly} the number
\(A_K=h^M P_K(b,\xi(b))\) is an algebraic integer. Infinitely many of
these numbers are nonzero by \eqref{eq:nonzero}, since \(b>1\) and
\(C_K(b)\ne0\). Their absolute norms are positive integers. At the
given real embedding we have \eqref{eq:realP}. At each other embedding
\(\sigma\), the hypothesis gives \(|\sigma(b)|\le1\), and
\(Y=\sigma(\xi(b))\) is fixed as \(K\) varies. Lemma~\ref{lem:disk}
therefore bounds each such conjugate. Along the nonzero subsequence,
\[
 0\le \log|N_{F/\Q}(A_K)|
 \le [F:\Q]M\log h-\delta K^3\log b+O_{b,\xi(b)}(K^2\log^3(2K)).
\]
The right side tends to \(-\infty\). This contradiction proves
\(\xi(b)\notin\Q(b)\).
\end{proof}

\section{A direct proof for reciprocal quadratic bases}\label{sec:quadratic}
For the Fibonacci sum there is only one other embedding, and it sends
\(b\) to \(1/b\). Here one can see the saving of \(E\) powers directly
in the conjugate determinant. We use the translated tails and the
exceptional matrix entry from Krisman's prime-adic calculation
\cite[\S5, (5.1)]{krisman}. At the reciprocal base, a bound on the
ordinary complex absolute values in each row gives a second proof of
Theorem~\ref{thm:fib}. It uses \eqref{eq:decay}--\eqref{eq:nonzero},
Laurent integrality and the degree estimate \eqref{eq:cost}.

\begin{proposition}\label{prop:inner}
For fixed \(0<|t|<1\) and \(Y\in\C\) there is a constant \(A_{t,Y}\)
such that \(|\Delta_K(t,Y)|\le |t|^E A_{t,Y}^{\,K}\) for every \(K\ge2\).
\end{proposition}
\begin{proof}
Write \(F_M(s)=\prod_a(s-r_a)\), \(\kappa=\prod_a r_a=t^{3M(M+1)/2}\),
and \(T_k=L_Y(s^k/F_M(s))\). Since \(D=(-1)^MF_M/\kappa\), the
determinant picks up \(\kappa^K\) in absolute value. We will show that
only the entry \(T_0\) costs a factor of \(|\kappa|^{-1}\).

Set \(\eta=\sum_{n\ge1}\chi(n)g(t^n)\) and \(Z=Y-\eta\). The identities
\(g(z)=g(1/z)\) and \(\chi(n+3a)=\chi(n)\) give
\(\eta-S_{3a}=\sum_{j\ge1}\nu_j r_a^j\). Define \(h_\ell=0\) for
\(\ell<0\) and \(\sum_{\ell\ge0}h_\ell z^\ell=\prod_a(1-r_a z)^{-1}\).
Polynomial division and partial fractions yield
\begin{align}
 T_k&=a_k+\mathbf1_{k=0}(-1)^M Z/\kappa,\label{eq:inner}\\
 a_k&=\sum_{j\ge1}\nu_j(h_{k-M-j}-h_{k-M+j})-Z h_{k-M}.\nonumber
\end{align}
Indeed the quotient of \(s^k\) by \(F_M\) supplies the first \(h\)-sum.
The pole at \(r_a\) contributes
\(-r_a^{k-1}(Y-S_{3a})/F'_M(r_a)\) to \(T_k\).
Expanding \(1/F_M\) at infinity gives
\(\sum_a r_a^\ell/F'_M(r_a)=h_{\ell-M+1}\) for \(\ell\ge0\).
The exponent \(\ell=-1\) occurs only for \(k=0\) in the term containing
\(Z\). Evaluation at zero gives
\(\sum_a r_a^{-1}/F'_M(r_a)=-1/F_M(0)=(-1)^{M+1}/\kappa\).
This yields precisely the exceptional term in \eqref{eq:inner}.

Both \(\sum_{j\ge1}|\nu_j|\) and the bound
\(\sum_\ell|h_\ell|\le\prod_{a\ge1}(1-|t|^{3a})^{-1}\) are finite,
uniformly in \(M\). Summing the shifted sequences in \eqref{eq:inner}
therefore gives \(\sum_{k\ge0}|a_k|=O_{t,Y}(1)\).
Multiplying the first row of \([T_{i+j}]\) by \(\kappa\) leaves every
row with bounded sum of absolute values. Hadamard's inequality and the
original factor \(\kappa^K\) give
\(|\Delta_K(t,Y)|\le|\kappa|^{K-1} A_{t,Y}^{\,K}\).
\end{proof}

To finish the direct proof, let \(b>1\) be a quadratic algebraic unit
with conjugate \(b^{-1}\), and suppose \(\xi(b)\in\Q(b)\).
Choose \(h\) as in the norm proof. The Laurent integrality of
\(C_K\Delta_K\) suffices to make
\(h^M C_K(b)\Delta_K(b,\xi(b))\) integral, since \(b^{-1}\) is integral.
The real embedding contributes at most \(-(K^3/4)\log b+O_b(K^2)\)
to the logarithm of the determinant norm by \eqref{eq:decay}.
At the other embedding Proposition~\ref{prop:inner} gives the upper
bound \(-E\log b+O_{b,Y}(K)\) with
\(Y\) the conjugate of \(\xi(b)\).
Cyclotomic reciprocity gives
\[
 |C_K(b)C_K(b^{-1})|
   =b^{-\deg C_K}|C_K(b)|^2
   =\exp\bigl((\deg C_K)\log b+O_b(K^2\log(2K))\bigr).
\]
Thus the logarithm of the absolute norm is at most
\(-\delta K^3\log b+O_{b,Y,h}(K^2\log^2(2K))\). By \eqref{eq:nonzero}
this again contradicts the positive integer norm for arbitrarily large
\(K\). Taking \(b=\phi^4\) and \(X=5\xi(b)\) proves the Fibonacci
assertion directly.

\section*{Verification}
Independent AI reviews covered the mathematics and exposition of the
December~6 manuscript. A separate audit checked both proofs in the Pisot and
Salem revision.

Run \texttt{make check} from the root of the source bundle.
In \texttt{checks/}, \texttt{check\_fibonacci.py} verifies \eqref{eq:two},
three symbolic determinants \((K,M)=(2,1),(2,2),(3,2)\), and 25 integral
specializations at both roots of \(t^2-7t+1\). It checks the Fibonacci
conversion through \(n=31\) and the recurrence identity at 264 pairs
\((T,n)\). The partial sums through \(n=30,31\) give
\[
 0.89083191213931631439087012<X<0.89083191213931631439087019.
\]
Using \(\pi>3.14\), \texttt{check\_margin.py} integrates Krisman's weights
\cite[\S7]{krisman} on rational intervals and bounds the tails to certify a
cubic saving greater than \(1/20\). The sharper bound in \eqref{eq:cost}
is Krisman's. For \eqref{eq:inner}, \texttt{check\_entry.py} compares the
partial-fraction formula with the single-pole recurrence in 770 exact tests
on finite moment sequences.


\begin{thebibliography}{9}
\small
\raggedright
\setlength{\itemsep}{0.25em}
\bibitem{cdt}
F. Calegari, V. Dimitrov and Y. Tang, \emph{The linear independence of
\(1,\zeta(2)\), and \(L(2,\chi_{-3})\)}.
\href{https://arxiv.org/abs/2408.15403v2}{arXiv:2408.15403v2}.
\bibitem{dnns}
D. Duverney, Ke. Nishioka, Ku. Nishioka and I. Shiokawa,
Transcendence of Rogers--Ramanujan continued fraction and reciprocal
sums of Fibonacci numbers, \emph{Proc. Japan Acad. Ser.~A Math. Sci.}
\textbf{73} (1997), 140--142.
\href{https://doi.org/10.3792/pjaa.73.140}{doi:10.3792/pjaa.73.140}.
\href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1060-10.pdf\#page=4}{Authors' 1998 exposition, Theorem~2, p.~94}.
\bibitem{elt}
H. Ei, F. Luca and Y. Tachiya, Linear independence results for the reciprocal
sums of Fibonacci numbers associated with Dirichlet characters,
\emph{Studia Sci. Math. Hungar.} \textbf{54} (2017), 61--81.
\href{https://doi.org/10.1556/012.2017.54.1.1354}{doi:10.1556/012.2017.54.1.1354}.
\href{https://www.mathsoc.jp/en/assets/file/meeting/kyoto-sangyo15sept/program/summary15sept_en_20150825.pdf}{Authors' 2015 announcement, talk 48}.
\bibitem{krisman}
S. Krisman, \emph{The series \(\sum_{m\ge1}m\,b^m/(b^{2m}+b^m+1)\)
is irrational for every integer \(b\ge2\)}, 2026.
\href{https://hexagonmath.org/abs/2612.00428v1}{Hexagon 2612.00428v1}.
\bibitem{lucas}
twinheterodox, \emph{A weighted reciprocal Lucas sum lies outside
\(\Q(\sqrt5)\)}, 2026.
\href{https://hexagonmath.org/abs/2611.00639v1}{Hexagon 2611.00639v1}.
\bibitem{uplift}
uplift-universal-inc, \emph{Irrationality of the \(q\)-Catalan value
\(\beta_{1/p}(2)\)}, 2026.
\href{https://github.com/uplift-universal-inc/q-catalan-irrationality/blob/main/paper/main.pdf}{Manuscript and determinant estimates}.
\bibitem{zudilin}
W. Zudilin, On the irrationality of generalized \(q\)-logarithm,
\emph{Res. Number Theory} \textbf{2} (2016), article 15.
\href{https://doi.org/10.1007/s40993-016-0042-x}{doi:10.1007/s40993-016-0042-x}.
\end{thebibliography}
\end{document}